\documentclass[aps,prl,10pt,reprint,twocolumn,superscriptaddress]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx,adjustbox}
\usepackage[
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Predicting Diffusively Broadened Density Waves in Interacting Gases},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\HS}{HS}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\bfr}{\mathfrak{b}}
\newcommand{\enat}{e}
\newcommand{\arod}{a_{\mathrm{r}}}

\begin{document}

\title{Predicting Diffusively Broadened Density Waves in Interacting Gases}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
What determines the width of a density wave, and how many initial measurements predict its subsequent motion? In the repulsive Lieb--Liniger gas at finite positive coupling, temperature and activity, we derive a calibrated thermal line from finite-volume Bethe form factors. We take $L\to\infty$ at fixed limiting $Lq^2=b>0$ and $t=s/q^2$, then $b\to\infty$. One large transfer accompanied by arbitrarily many small transfers exhausts the static susceptibility. Their relative phases give a heat attenuation $e^{-|s|\gamma(k)/2}$ at rapidity $k$. Initial density waves and the scattering phase reconstruct the evolved mode with vanishing thermal mean-square error. Predicting the uncalibrated density over an interval of diffusive times still costs $\Theta(1/q)$ single-copy means under either an operator band or a total entropy budget, at any fixed error below the no-record radius. The same cost holds for hard rods with a continuous spread of velocities and becomes bounded for finitely many speeds. A one-sided particle count distinguishes the signs of the scattering displacement even when a width measurement cannot.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

A long-wavelength density wave in an interacting integrable gas carries a distribution of effective velocities. Diffusive broadening is visible on the scale $t=s/q^2$~\cite{DeNardis2018PRL,DeNardis2019GHD,Gopalakrishnan2018,FerrariOlla2024,Huebner2025LR,Huebner2026Rods}. Does the full rapidity-resolved line follow from finite-volume Bethe states? If the scattering displacement can be predicted from the initial state, what does it cost to predict an entire time trace?

Two structural distinctions govern the answers. The first separates the number of independent \emph{inputs} from the polynomial \emph{order} required to use them. In thermal equilibrium, the evolved density wave is determined in the mean-square norm with zero residual by initial normal waves alone, whose joint law is fixed by the static thermal covariance; nevertheless, the explicit predictor is an exponential of initial fields and therefore involves arbitrarily high Wick products. Neither equality of a Green--Kubo diffusion coefficient nor agreement through a first gradient correction determines the full line shape: for example, an equal mixture of two heat kernels has the same leading width coefficient as a single heat kernel with their mean diffusivity, yet decays differently at every finite $s>0$. Likewise, for general non-Gibbs preparations, even matching the entire joint probability law of Bethe populations together with leading one- and two-point records of fixed short marks in the window $|n|\le C\sqrt L$ can leave an $O(1)$ error in the future density mean (Supplemental Material~\cite{SM}, L9).

The second distinction separates \emph{broadening} from \emph{ballistic frequency dispersion}. Even when the entire diffusive broadening comes deterministically from the initial state, predicting an ordinary density wave over $s\in I$ requires resolving the carrier's ballistic frequencies $\omega = qv$ over a physical duration $|I|/q^2$, which carries a time-bandwidth product proportional to $(q\,\Delta v)|I|/q^2 \propto 1/q$. Consequently, the number of initial single-copy scalar mean channels scales as $\Theta(1/q)$ for a smooth continuum of velocities, yet stays $O(1)$ when the velocity distribution has finite support, even though both regimes can be realized within a single interacting hard-rod gas and both can be predicted using $O(1)$ measurement settings.

We establish these results rigorously for two microscopic models on a periodic ring of physical circumference $L$: the repulsive quantum Lieb--Liniger Bose gas (in units $\hbar = 2m_{\mathrm{atom}} = 1$),
\begin{equation}
  H_N = -\sum_{i=1}^N \partial_{x_i}^2
        + 2c\sum_{1\le i<j\le N} \delta(x_i - x_j),
  \label{eq:LLH}
\end{equation}
in the grand-canonical Gibbs state $\sigma = Z^{-1} z^N e^{-\beta H}$ at every fixed $0<c,\beta,z<\infty$ (summing over both particle number $N$ and the full Bethe spectrum~\cite{Dorlas1993,Emsiz2010}), and the classical gas of $N$ equal-length hard rods of length $\arod>0$ at fixed density $N/L\to n>0$ ($r = 1-\arod n > 0$). The spatial density wave at wave number $q = 2\pi m/L > 0$ ($m\in\Z_+$) is
\begin{equation}
  X_m = L^{-1/2}\sum_{j=1}^N e^{iqx_j},
  \qquad
  Y_s = \sqrt{\frac{2}{\chi}}\,\operatorname{Re} X_m(t),
  \label{eq:XmYs}
\end{equation}
evaluated on the diffusive clock $t = s/q^2$, where $\chi$ is the asymptotic static susceptibility so that $Y_s$ has unit asymptotic thermal root-mean-square (rms) norm. A finite signal in $Y_s$ corresponds to a particle-density modulation per unit length of order $L^{-1/2}$.

\emph{Order of limits.}---Throughout this work we take the ordered limit
\begin{equation}
L\to\infty,\quad Lq^2\to b>0,\quad t=s/q^2;\quad\text{then } b\to\infty.
  \label{eq:limits}
\end{equation}
Keep all spectral-list, soft-harmonic and polynomial cutoffs fixed as $L$ grows. Refine them at fixed $b$, then let $b$ grow to suppress windings and thermal zero-mode fluctuations. The estimates depend on $b$; taking the volume limit at fixed nonzero $q$ would require a different argument.

\emph{Relation to prior work.}---Our earlier Euler-scale results concerned the three densities after scalar release~\cite{WenScalar2026} and the preparation dependence of currents and interval states~\cite{WenCurrents2026}. Here we test a homogeneous gas at fluctuation resolution and on the longer wavelength-squared clock.

On diffusive broadening itself, De Nardis, Bernard, and Doyon~\cite{DeNardis2018PRL,DeNardis2019GHD} (see Eqs.~(5), (9)--(10), and (13) of~\cite{DeNardis2018PRL}, and p.~4 assumptions (a)--(b), Secs.~2.4, 3.3, 4.1--4.3, and 5 of~\cite{DeNardis2019GHD}) derived the scattering diffusion coefficient $\gamma(k)/2$ and its linear-spreading factor of $1/2$ via generalized hydrodynamics and annihilation-pole arguments, while Gopalakrishnan \emph{et al.}~\cite{Gopalakrishnan2018} (supplementary Eqs.~(12)--(19)) obtained the same width from a kinetic velocity-fluctuation calculation. Granet~\cite{Granet2021} derived the exact finite-volume normalized density determinant (Eqs.~(15)--(19), cross-checked with De Nardis and Panfil~\cite{DeNardisPanfil2015}, Eqs.~(2.8), (2.12)--(2.14), Sec.~2.2) and obtained a low-density exponential ray attenuation (Eqs.~(100)--(103), Secs.~6.1--6.2). We advance beyond~\cite{DeNardis2018PRL,DeNardis2019GHD,Granet2021} by deriving the \emph{entire} finite-density spectral line at fixed $0<c,\beta,z<\infty$, its exact fixed-$b$ bridge, and zero-residual $L^2(\sigma)$ reconstruction directly from finite-volume amplitudes and static susceptibility exhaustion, importing neither dilute expansions nor thermodynamic-limit form-factor postulates. We also clarify how a vanishing single-move weight $e^{-\Lambda_k}\to 0$ coexists with thermodynamic dressed pairs~\cite{Granet2021,DeNardisPanfil2018}. For hard rods, Ferrari and Olla~\cite{FerrariOlla2024} (Eqs.~(2.11)--(2.15), Sec.~3, Thm.~3.2, Eq.~(3.8)) proved velocity-dependent Brownian shifts of recentered fluctuation fields, and H\"{u}bner \emph{et al.}~\cite{Huebner2025LR,Huebner2026Rods} studied long-range pair feedback (Eqs.~(1)--(11), (S39)--(S45) of~\cite{Huebner2025LR}) and conditional rank-map variance truncations (Secs.~2--3, Eqs.~(18)--(31) of~\cite{Huebner2026Rods}). Here a periodic derivative identity yields exact all-order $q^2 t$ amplitudes and phases without localization hypotheses or cumulant truncations, while experimental density-wave relaxation via rapidity spread~\cite{Cataldini2022} motivates the direct density observables. Finally, our $\Theta(1/q)$ mean-channel lower bound must overcome the fact that $L^2$ orthogonality does not imply absolute-loss rigidity~\cite{Malykhin2022} (Thms.~A, 1.1--1.2, and B).

The Supplemental Material~\cite{SM} gives the spectral and coherent-state arguments in L, the joint readout and information bounds in P, and the static estimates in S, E and V.

\section{Finite-Volume Form Factors, Sum-Rule Exhaustion, and the Calibrated Line}
\label{sec:line}

\subsection{Equilibrium Bethe data and finite-volume amplitude}
\label{sec:formfactor}

In the repulsive Lieb--Liniger gas~\eqref{eq:LLH}, an $N$-particle eigenstate on the ring of length $L$ is specified by distinct Bethe integers (or half-integers for even $N$) $I_1<\cdots<I_N$ whose rapidities $\lambda_1<\cdots<\lambda_N$ satisfy
\begin{equation}
  L\lambda_i + \sum_{l=1}^N \phi(\lambda_i - \lambda_l) = 2\pi I_i,
  \qquad
  \phi(x) = 2\arctan\!\left(\frac{x}{c}\right),
  \label{eq:BAE}
\end{equation}
with scattering kernel $K(x) = \phi'(x) = 2c/(c^2+x^2)$. By Dorlas~\cite{Dorlas1993} (Thms.~3.1, 5.1, and Eq.~(5.64)) and Emsiz~\cite{Emsiz2010} (Thm.~1 and Eqs.~(8)--(10)), these eigenstates form a complete orthogonal basis in each $N$-particle sector (with no thermodynamic completeness postulate required).

At fixed $0<c,\beta,z<\infty$, let $r(k)$ denote the equilibrium occupied rapidity density per unit length and $\vartheta(k)\in(0,1)$ the Fermi filling factor solving the thermodynamic Bethe ansatz equations (Sec.~L1 of~\cite{SM}). Acting on functions of rapidity with Lebesgue integration, define the dressing operator $D$, dressed unity $A$, effective velocity $v$, particle-hole weight $F$, signed scattering-displacement vertex $U$, susceptibility measure $d\chi$, and inverse-dressed operator $M$ by
\begin{equation}
\begin{gathered}D=(1-K\vartheta/(2\pi))^{-1},\quad A=D1,\quad v=D(2k)/A,\\
 F=r(1-\vartheta),\quad U(p,k)=\frac{(DK)(p,k)}{A(k)},\\
 d\chi(k)=F(k)A(k)^2\,dk,\end{gathered}
  \label{eq:TBAdefs}
\end{equation}
together with $(Mf)(x) = (D^{-1}(Af))(x) = A(x)f(x) - \int K(x-p)r(p)f(p)\,dp$, so that $M^{-1} = A^{-1}D$, $A(x) = 1 + \int K(x-p)r(p)\,dp$, and $r(k) = \vartheta(k)A(k)/(2\pi)$. Notice that $U(p,k)>0$ everywhere for $c>0$ and $\chi = \int d\chi(k) \in (0,\infty)$ is the equilibrium static density variance per unit length (Sec.~S4 of~\cite{SM}).

Consider a transition $\lambda\to\mu$ of total momentum $q = 2\pi m/L$ generated by displacing one occupied integer at index $h$ (initial rapidity $k=\lambda_h$) by $m - D_0$, where $D_0 = \sum_{\alpha=1}^j d_\alpha$, and simultaneously displacing $j$ other occupied integers (initial rapidities $p_1,\dots,p_j$) by fixed nonzero integers $d_1,\dots,d_j$ to empty target integers, leaving all remaining integer labels fixed. Call these $j+1$ labels \emph{active}, assume $j$ and $|d_\alpha|$ are bounded and $k,p_1,\dots,p_j$ lie in a fixed compact set separated by a fixed positive distance, and let $\epsilon_{\mathrm{ord}}\in\{\pm 1\}$ be the sign of the permutation sorting the final rapidities $\mu$. Define
\begin{equation}
\Lambda_k=\frac{b}{12}\int F(p)U(p,k)^2\,dp.
  \label{eq:Lambdak}
\end{equation}

\begin{proposition}[Finite-volume form-factor asymptotic]
\label{prop:ff}
As $L\to\infty$ with $b_L = Lq^2 \to b\in(0,\infty)$, uniformly on the above compact separated active transitions over sets of thermal probability tending to one, the normalized matrix element of $X_m$ satisfies
\begin{equation}
  (X_m)_{\mu\lambda}
  = \frac{\epsilon_{\mathrm{ord}}}{\sqrt{L}}\,
    A(k)\,e^{-\Lambda_k/2}
    \prod_{\alpha=1}^j \frac{q\,U(p_\alpha,k)}{2\pi d_\alpha}
    \big(1 + o(1)\big).
  \label{eq:ff_asymp}
\end{equation}
For a single fixed step $m=d\ne 0$ ($j=0$, $q=2\pi d/L$) as $L\to\infty$, $(X_d)_{\mu\lambda} = \epsilon_{\mathrm{ord}} L^{-1/2} A(k)(1+o(1))$.
\end{proposition}

\emph{Critical derivation.}---Write $\delta_i = \mu_i - \lambda_i$, $\Delta y_i = 2\pi\Delta I_i/L$, empirical measures $r_L = L^{-1}\sum_l \delta_{\lambda_l}$ and $r_\mu = L^{-1}\sum_l \delta_{\mu_l}$, and the backflow shift $B(x) = \sum_l [\phi(\mu_l-x) - \phi(\lambda_l-x)]$ with $B_i = B(\lambda_i)$. Subtracting~\eqref{eq:BAE} for $\mu$ and $\lambda$ gives the exact displacement identity
\begin{equation}
  \delta_i \bar{A}_i = \Delta y_i + \frac{B_i}{L},
  \qquad
  \bar{A}_i = \int_0^1 A_{r_\mu}(\lambda_i + u\delta_i)\,du,
  \label{eq:disp}
\end{equation}
with $\sum_i |\delta_i| \le \sum_i |\Delta y_i| \le q + O(1/L)$ and inactive shifts $\delta_i = O(q/L)$. Substituting~\eqref{eq:disp} into $B(x)$ with $\widetilde{K}_l(x) = \int_0^1 K(\lambda_l+u\delta_l-x)\,du$ produces a positive source bounded below by $Cq/(1+x^2)$ (by compactness of the active rapidities) plus a positive matrix on $B_i$ whose column sums are strictly below $1$ (since $L^{-1}\sum_i \widetilde{K}_l(\lambda_i)/\bar{A}_l = (\bar{A}_l-1)/\bar{A}_l + O(q/L)$). Hence $B(x)>0$ everywhere for large $L$, ruling out vanishing sine denominators below. Moreover, tightness and uniqueness of the integral equation from $\sup\vartheta<1$ yield uniformly on compacts in probability (Sec.~L3 of~\cite{SM})
\begin{equation}
\begin{aligned}
 B(x)/q&\to U(x,k)= K(x-k)/A(k)\\
 &\quad+\int K(x-p)\frac{r(p)}{A(p)}U(p,k)\,dp.
 \end{aligned}
  \label{eq:BtoU}
\end{equation}

We now take the exact finite-volume normalized density determinant of Granet~\cite{Granet2021} (Eqs.~(15)--(19); cross-checked in~\cite{DeNardisPanfil2015}, Eqs.~(2.8), (2.12)--(2.14)) and select the main hole $h$ as the arbitrary subtraction index. Put $A_i = A_{r_L}(\lambda_i)$, $A_i^+ = A_{r_\mu}(\mu_i)$, $T_{il} = K(\lambda_i-\lambda_l)/(LA_i)$ (and $T^+$ at $\mu$),
\begin{equation}
\begin{aligned}
 V_i&=\prod_l\frac{\mu_l-\lambda_i+ic}{\lambda_l-\lambda_i+ic}=|V_i|e^{-iB_i/2},\\
 P_i&=\prod_{l\ne i}\frac{\mu_l-\lambda_i}{\lambda_l-\lambda_i},\quad S_i=2\sin(B_i/2),\\
 C_{il}&=\frac{(\lambda_i-\lambda_l)(\mu_i-\mu_l)}{(\mu_i-\lambda_l)(\lambda_i-\mu_l)},
\end{aligned}
  \label{eq:ff_pieces}
\end{equation}
and define the matrix $W$ with row $h$ identically zero and, for $i\ne h$,
\begin{equation}
  W_{il} = -\frac{\delta_i P_i}{|V_i|S_i}
           \big[K(\lambda_i-\lambda_l) - K(\lambda_h-\lambda_l)\big].
  \label{eq:Wmat}
\end{equation}
Pairing the absolute Vandermonde products with the mixed Cauchy factors using the unsorted moves supplies $\epsilon_{\mathrm{ord}}$, while the overall phase simplifies via $-i^{N+1}(-i)^{N-1}=1$, yielding the exact identity
\begin{equation}
\begin{aligned}
 &\sqrt L(X_m)_{\mu\lambda}=\epsilon_{\rm ord}\frac{q\,\mathcal R}{A_h\delta_h}\prod_{i\ne h}\frac{S_i}{LA_i\delta_i}\\
 &\quad\times\prod_{i<l}C_{il}\,\frac{\det(1+W)}{\sqrt{\det(1-T)\det(1-T^+)}},\\
 &\mathcal R=\prod_i\sqrt{A_i/A_i^+}\prod_{i\ne h}|V_i|\\
 &\quad\times\left(\prod_{i,l}\frac{|\lambda_i-\lambda_l+ic|}{|\mu_i-\mu_l+ic|}\right)^{1/2}.
\end{aligned}
  \label{eq:exact_ff}
\end{equation}

Three asymptotic mechanisms determine~\eqref{eq:ff_asymp} from~\eqref{eq:exact_ff} (Sec.~L3 of~\cite{SM}):
\begin{enumerate}
  \item \emph{Cancellation of extensive logs in $\mathcal{R}$.} With $f(x)=\log|x+ic|$, the double sums in $\log\mathcal{R}$ combine into mixed minus half of each like-like sum; a second finite difference bounds them by $\frac{1}{2}\|f''\|_\infty (\sum_i |\delta_i|)^2 = O(q^2)$, while the $A$ factors and restoring $|V_h|$ cost $O(q)$, so $\mathcal{R} = 1 + o(1)$. Neither extensive log may be estimated separately.
  \item \emph{Regular determinant ratio equals $A_h$, not unity.} For inactive rows, $|V_i|=1+O(q)$, $S_i/B_i=1+O(q^2)$, and the spectator part of $P_i$ is $1+O(q\log L)$; the active factors have mean absolute deviation $O(q\log L)$ across all rows because their centers are separated by $O(L)$ sites. On small-step rows $P_i=O(1)$ and the row weight is $O(1/(Lq))$. Hadamard bounds on the principal-minor expansion compare $1+W$ to $1 - T + u w^{\mathrm{t}}$, where $u_i = 1/(LA_i)$ and $w_l = K(\lambda_h-\lambda_l)$, while $\det(1-T^+) - \det(1-T) = o(1)$ with both determinants bounded away from zero ($T$ is similar to a positive semidefinite matrix with row sums $\le 1 - 1/\max A_i < 1$ and $\Tr T = O(1)$). Since $(1-T)^{-1}u = \mathbf{1}/L$, the matrix-determinant lemma gives $\det(1-T+uw^{\mathrm{t}})/\det(1-T) = 1 + w^{\mathrm{t}}\mathbf{1}/L = A_h$, supplying the essential dressed vertex $A(k)$.
  \item \emph{Partial restoration of the singular product leaves empty targets.} The main prefactor gives $q/(A_h\delta_h) = 1+o(1)$, and each small step contributes $S_\alpha/(LA_\alpha\delta_\alpha) = q U(p_\alpha,k)/(2\pi d_\alpha)(1+o(1))$ by~\eqref{eq:disp}--\eqref{eq:BtoU}. On inactive rows, $\sum_{i\text{ inactive}}\log[S_i/(LA_i\delta_i)] = -\sum_i B_i^2/24 + o(1)$ because $Lq^4\to 0$. All $C_{il}$ are positive for large $L$; active-inactive pairs sum to $O(q\log L)$ by empty-target spacing, whereas two inactive rows at fixed nonzero integer difference $d = I_l - I_i$ contribute $B_i B_l/(2\pi d)^2 + O_d(q^3 + q^2/L)$. Using $\sum_{d\ne 0}(2\pi d)^{-2}=1/12$, the occupied-occupied Cauchy factors cancel the sine loss at occupied destinations ($n_{I_i+d}=1$), leaving only empty destinations ($1-n_{I_i+d}=1$):
  \begin{equation}
    -\frac{1}{2}\sum_i B_i^2 \sum_{d\ne 0}
      \frac{1 - n_{I_i+d}}{(2\pi d)^2} + o(1)
    \longrightarrow -\frac{\Lambda_k}{2},
    \label{eq:empty_loss}
  \end{equation}
  using~\eqref{eq:BtoU} and the equilibrium moving-integer occupation law from Gibbs permutation weights (Secs.~L2 and~S2 of~\cite{SM}).
\end{enumerate}

\subsection{Sum-rule exhaustion by positivity}
\label{sec:exhaustion}

Define the Poisson intensity measure conditional on the principal rapidity $k$:
\begin{equation}
  \nu_k(dp, d) = \frac{b\,F(p)\,U(p,k)^2}{(2\pi d)^2}\,dp,
  \qquad d\in\Z\setminus\{0\}.
  \label{eq:Poisson}
\end{equation}
Notice that $\nu_k(\R\times(\Z\setminus\{0\})) = \Lambda_k$. Summing the thermal transition weight $\sigma_\lambda |(X_m)_{\mu\lambda}|^2$ over starting occupied integers with empty targets on compact separated lists of bounded step sizes (using $1/j!$ to remove permutations of the $j$ small moves, which pair uniquely on separated clusters) converges to the positive measure (Sec.~L4 of~\cite{SM})
\begin{equation}
  d\chi(k)\,e^{-\Lambda_k}\,\frac{1}{j!}
  \prod_{\alpha=1}^j \nu_k(dp_\alpha, d_\alpha).
  \label{eq:spectral_law}
\end{equation}
This is a law of \emph{microscopic spectral weight}, not a stochastic collision process imposed on the Hamiltonian.

Crucially, exhausting the compact domains, shrinking the separations, and lifting the bounds on $j$ and $|d_\alpha|$ gives total mass $\int d\chi(k)\,e^{-\Lambda_k}\sum_{j=0}^\infty \Lambda_k^j/j! = \chi$, which equals the static thermal variance $\lim_{L\to\infty}\Tr(\sigma X_m^\dagger X_m)$ independently computed from equilibrium thermodynamics (Sec.~S4 of~\cite{SM}). By positivity of $\sigma_\lambda |(X_m)_{\mu\lambda}|^2$, the total squared mass of \emph{all} omitted transitions---including atypical microstates, colliding clusters, large step counts, and arbitrary unobserved sectors---has $\limsup$ bounded by the omitted mass in~\eqref{eq:spectral_law}. Consequently, no family of bounded diagonal-in-transfer multipliers, including real-time phases $e^{it\Delta E}$ at $t=O(q^{-2})$, can revive a finite missing weight.

This resolves a subtle point emphasized in~\cite{Granet2021,DeNardisPanfil2018}: the squared-mass fraction carried by a single finite-volume Bethe move ($j=0$) at rapidity $k$ is $e^{-\Lambda_k}$, which tends to \emph{zero} as $b\to\infty$. A thermodynamic dressed particle-hole pair and one bare finite-volume move are distinct notions; in the diffusive scaling limit the entire line weight resides on the Poisson cloud~\eqref{eq:spectral_law} of additional lattice steps, yet static sum-rule positivity exhausts $\chi$ without interchanging the fixed-$q$ thermodynamic limit. By the same positivity argument at fixed $m=d$, single moves alone saturate $\chi$ as $L\to\infty$.

\subsection{Nonlocal charge calibration, thermal zero mode, and the spectral line}
\label{sec:calibrated_line}

Under a retained transition $\lambda\to\mu$, varying the energy $E = \sum_i \lambda_i^2$ through the Bethe equations~\eqref{eq:BAE} uses $M_{R_u}v_{R_u}=2k$ and self-adjointness in the empirical measure $R_u$ along the straight path in Bethe integers (Sec.~L5 of~\cite{SM}). Since $\Delta y_h = q - \sum_{\alpha=1}^j 2\pi d_\alpha/L$, the energy transfer decomposes as
\begin{equation}
  \Delta E
  = q\,v_L(k_*^L)
    + \sum_{\alpha=1}^j \frac{2\pi d_\alpha}{L}\big[v(p_\alpha) - v(k)\big]
    + o_{\Prob}(q^2),
  \label{eq:dE}
\end{equation}
where $k_*^L=Y_L^{-1}(y_h+q/2)$ is the recoil midpoint in integer coordinates, $Y_L(x)=x+\int\phi(x-p)r_L(dp)$, $y_i=2\pi I_i/L$, and $M_{r_L}v_L=2k$. Using the starting rapidity instead changes the phase by order one. The midpoint error is $O(q^3t+qt/L+t/L^2)=o(1)$ on a fixed list. Each extra step acquires the relative phase $2\pi d_\alpha a_{p_\alpha}$, where
\begin{equation}
  a_p := \frac{\big(v(p) - v(k)\big)s}{b}.
  \label{eq:ap}
\end{equation}

Because the carrier phase $q v_L(k_*^L) t = s v_L(k_*^L)/q$ oscillates rapidly with $k$, an unfiltered density correlation $\Tr(\sigma X_m^\dagger X_m(t))$ integrates rapidly dephasing velocities and loses order-one contrast. To isolate the mode-resolved line using \emph{initial} observables alone---and without ever using measured energy transfer $\Delta E$ as a velocity tag---we filter transitions by commuting additive conserved charges $Q_g = \sum_j g(\lambda_j)$ whose derivatives are built from the \emph{fixed equilibrium reference} $(D,A,v)$ (Sec.~L6 of~\cite{SM}).

Given a smooth compactly supported amplitude $\tilde{a}(k)$, choose an integer $r_0\ge 1$ such that $|s|\sup_{\supp\tilde{a}}|v'/A|/(2r_0) < \pi/2$, and define the $L$-dependent nonlocal charge $Q_{g_L}$ by $g_L(0)=0$ and
\begin{equation}
\begin{aligned}
 g_L' &=M f_L=D^{-1}(Af_L),\\
 f_L(k)&=\frac{\tilde a(k)\exp[isv(k)/(r_0q)]}{\sinc(sv'(k)/(2r_0A(k)))},
\end{aligned}
  \label{eq:charge_filter}
\end{equation}
extended by zero outside the supporting neighborhood, with $\sinc(x) = (\sin x)/x$ ($\sinc(0)=1$). Real and imaginary parts of $Q_{g_L}$ are commuting bounded-mark conserved charges (their derivatives decay quadratically outside the compact core). Define the initial filtered operator $B_m[\tilde{a},s] = \mathcal{T}_{g_L, H_0} X_m$ by multiplying each matrix element $(X_m)_{\mu\lambda}$ by $H_0(\Delta Q_{g_L}/q)$, where $H_0:\C\to\C$ is a smooth compactly supported function equaling $z_0^{r_0}$ on $|z_0|\le 1 + \|\tilde{a}\|_\infty$. Equivalently, $B_m[\tilde{a},s]$ is an absolutely integrable Fourier superposition of conjugations of $X_m$ by $\operatorname{Re} Q_{g_L}$ and $\operatorname{Im} Q_{g_L}$ at strengths of order $1/q$; it never alters $H$ during evolution and has sector operator norm $O(\|\tilde{a}\|,s,N/\sqrt{L})$.

Along the transition path $R_u$, $M_{R_u}^{-1} g_L' = f_L + o_{\Prob}(1)$ uniformly (Secs.~L6 and~S3 of~\cite{SM}), and averaging $f_L(k_*^L + (u-\frac{1}{2})q/A(k_*^L))$ across the recoil interval $u\in[0,1]$ generates exactly the factor $\sinc(s v'(k_*^L)/(2r_0 A(k_*^L)))$, canceling the denominator of~\eqref{eq:charge_filter}. Meanwhile, finitely many extra steps perturb $\Delta Q_{g_L}/q$ only by $O(1/(Lq)) \to 0$, even though their time phases in~\eqref{eq:dE} are $O(1)$. Hence
\begin{equation}
  \frac{\Delta Q_{g_L}}{q}
  = \tilde{a}(k_*^L)\exp\!\left[\frac{isv(k_*^L)}{r_0 q}\right]
    + o_{\Prob}(1),
  \label{eq:dQ_limit}
\end{equation}
so raising to the $r_0$-th power inside $H_0$ restores the full compensating phase $e^{isv(k_*^L)/q}$ without dividing by zeros of $\sinc$. Omitting the $\sinc$ calibration would falsely report free recoil as attenuation. Polarizing $(a_0 + z_1 h)^{r_0}/r_0$ over $r_0+1$ roots of unity (with $a_0 = 1$ on $\supp h$) yields a finite linear combination $B_m(h,s)$ producing any smooth compact complex rapidity weight $h(k)$.

At fixed aspect ratio $b$, two contributions govern the attenuation of $\Tr(\sigma B_m(h,s)^\dagger X_m(t))$. First, summing the discrete characteristic function of the Poisson cloud~\eqref{eq:spectral_law} with relative phases $2\pi d_\alpha a_{p_\alpha}$ and using the periodic Bernoulli identity $\sum_{d\ne 0}[1-\cos(2\pi d a)]/(2\pi d)^2 = \frac{1}{2}\bfr(a)$, where
\begin{equation}
  \bfr(a) := \{a\}\big(1 - \{a\}\big),
  \qquad \{a\} = a - \lfloor a\rfloor \in [0,1),
  \label{eq:bridge_fn}
\end{equation}
produces the sample-velocity-centered bridge factor
\begin{equation}
  C_b(k,s)
  = \exp\!\left[
      -\frac{b}{2}\int F(p)\,U(p,k)^2\,\bfr(a_p)\,dp
    \right].
  \label{eq:Cb}
\end{equation}
Second, because $B_m(h,s)$ calibrates against the deterministic equilibrium velocity $v(k_*^L)$ rather than the fluctuating sample velocity $v_L(k_*^L)$, the residual zero-mode phase $\exp[is\sqrt{L}(v_L-v)(k_*^L)/\sqrt{b}]$ survives at fixed $b$ (Sec.~L8 of~\cite{SM}). Writing $\xi_L = \sqrt{L}(r_L - r)$ and expanding $M(v_L - v) = -(M_{r_L}-M)v_L$ gives, uniformly on compacts in probability,
\begin{equation}
  \sqrt{L}(v_L - v)(k) = \xi_L(H_k) + o_{\Prob}(1),
  \label{eq:vL_fluct}
\end{equation}
where $H_k(p) := [M_x^{-1}\{K(x-p)(v(p)-v(x))\}](k)$ satisfies the exact dressing identity
\begin{equation}
  (D H_k)(p) = U(p,k)\big(v(p) - v(k)\big).
  \label{eq:DHk}
\end{equation}
By treating any ordered product of $a$ finite-range marked boxes as a single composite insertion and splitting across the longest edge of a minimum bottleneck tree, connected static cumulants of short marks decay exponentially in inter-cluster separation and scale as $O_a(L)$, proving a joint central limit theorem for $\xi_L$ (Secs.~L8 and~S1 of~\cite{SM}). Thus $\xi_L(H_k)$ converges in law as a continuous Gaussian field on compacts with static variance
\begin{equation}
J(k)=\int F(p)\,U(p,k)^2\big(v(p)-v(k)\big)^2\,dp.
  \label{eq:Jk}
\end{equation}
Because the small-step contractions and hard empirical measure converge in probability to deterministic integrals while the column-dependent zero mode converges in law, their joint limit factorizes without any independence postulate, multiplying $C_b(k,s)$ by $\exp[-s^2 J(k)/(2b)] = \exp[-\frac{b}{2}\int F(p)U(p,k)^2 a_p^2\,dp]$.

\begin{theorem}[Calibrated thermal line and finite-aspect bridge]
\label{thm:line}
Let $0<c,\beta,z<\infty$ and let $h$ be smooth and compactly supported. At every fixed $b\in(0,\infty)$ and $s\in\R$,
\begin{equation}
  \lim_{\substack{L\to\infty\\Lq^2\to b}}
    \Tr\!\big(\sigma B_m(h,s)^\dagger X_m(t)\big)
  = \int \overline{h(k)}\,C_b^{\mathrm{th}}(k,s)\,d\chi(k),
  \label{eq:finite_b_line}
\end{equation}
where the finite-aspect thermal line factor is
\begin{equation}
  C_b^{\mathrm{th}}(k,s)
  = \exp\!\left\{
      -\frac{b}{2}\int F(p)\,U(p,k)^2
      \big[\bfr(a_p) + a_p^2\big]\,dp
    \right\}.
  \label{eq:Cbth}
\end{equation}
Taking $b\to\infty$ subsequently yields the diffusive line
\begin{equation}
\begin{aligned}
 &\lim_{b\to\infty}\lim_{L\to\infty,\,Lq^2\to b}\Tr\!\left(\sigma B_m(h,s)^\dagger X_m(t)\right)\\
 &\qquad=\int \overline{h(k)}\,e^{-|s|\gamma(k)/2}\,d\chi(k),
\end{aligned}
  \label{eq:inf_b_line}
\end{equation}
with diffusion constant $D_{\mathrm{heat}}(k) = \gamma(k)/2$ ($\partial_t f = D_{\mathrm{heat}}\partial_x^2 f$) and variance rate
\begin{equation}
  \gamma(k) = \int F(p)\,U(p,k)^2\,|v(p) - v(k)|\,dp.
  \label{eq:gamma}
\end{equation}
For fixed compact $k,s$, $|C_b^{\mathrm{th}}(k,s) - e^{-|s|\gamma(k)/2}| = O_K(e^{-c_K b^2})$ as $b\to\infty$.
\end{theorem}

The $O_K(e^{-c_K b^2})$ convergence of the thermal line factor~\eqref{eq:Cbth} follows from the elementary identity
\begin{equation}
  \bfr(a) + a^2 = |a|
  \qquad \text{for all } |a|\le 1,
  \label{eq:magic_id}
\end{equation}
whereas $\bfr(a) + a^2 > |a|$ strictly for $|a|>1$ (forming the piecewise-linear curve joining $(n,n^2)$ for $n\in\Z$, as illustrated in Fig.~\ref{fig:main}(a)), because winding paths resample the same initial periodic interval on successive turns. Since $v(p) = 2p + O(1)$ and $F(p)$ has Gaussian thermal tails, the region $|a_p|>1$ lies at $|p|\gtrsim b/|s|$ and contributes only $O_K(e^{-c_K b^2})$. By contrast, centering at the sample velocity removes the $a_p^2$ term and leaves $C_b(k,s)$, which differs from $e^{-|s|\gamma(k)/2}$ by $O_K(s^2/b)$ (and replacing $v_L$ by $v$ without invoking the static CLT yields an $O_K(|s|/\sqrt{b})$ norm bound; Secs.~L6 and~L8 of~\cite{SM}).

Three immediate operational consequences follow from Theorem~\ref{thm:line} (Sec.~L6 of~\cite{SM}):
\begin{enumerate}
  \item \emph{Heat profile and Lorentzian line.} Narrowing $h$ around a target rapidity $k$ after the ordered limits, scanning $u = q\sqrt{t}$ ($s = u^2$) and Fourier inverting against Schwartz tests yields a centered Gaussian displacement profile of variance $\gamma(k)t$. Scanning frequency detuning $\Delta\omega/q^2$ instead yields a Lorentzian (Cauchy) profile of half-width $\gamma(k)/2$.
  \item \emph{Dilute consistency.} Expanding~\eqref{eq:gamma} as $z\to 0$ gives $A\to 1$, $v(p)\to 2p$, $U(p,k)\to K(p-k)$, so $|s|\gamma(k)/2=2c^2 |s|\int r(p)|2k-2p|(c^2+(k-p)^2)^{-2}\,dp+O_s(z^2)$, matching the low-density ray exponent of Granet~\cite{Granet2021} (Eq.~(103)), while our proof operates at every fixed finite activity.
  \item \emph{Linear-response realization.} Perturbing the log-weight of $\sigma$ by an infinitesimal Hermitian quadrature of $B_m(h,s)$, differentiating at zero \emph{before} taking $L\to\infty$, and releasing at $t=0$ reproduces~\eqref{eq:finite_b_line}--\eqref{eq:inf_b_line}: on retained transitions $\Delta E\to 0$ so the Kubo--Mori logarithmic mean of the two Gibbs weights is asymptotic to their arithmetic mean, while omitted transitions and the difference between Wightman and symmetric correlations vanish by sum-rule positivity and the number $f$-sum rule $\langle[X_m^\dagger,[H,X_m]]\rangle = 2q^2\langle N\rangle/L$.
\end{enumerate}

\section{Zero-Residual Thermal Reconstruction, Hard Rods, and Wick Degree}
\label{sec:norm_rods}

\subsection{Unified static representation and zero-residual reconstruction}
\label{sec:l2_recon}

Theorem~\ref{thm:line} governs overlaps; we now state the stronger, phase-sensitive reconstruction in the thermal mean-square norm $\|T\|_\sigma^2 := \Tr(\sigma T^\dagger T)$ (or stationary mean square in the classical gas). Write $dF(p)=F(p)\,dp$ for the gas. Let $Z_d(dp)$ ($d\in\Z_+$, $Z_{-d} = \overline{Z_d}$) be independent complex circular Gaussian noises of intensity $dF(p)$, and let $H(dk,dx)$ be an independent circular Gaussian noise of intensity $dF(k)\,dx$ on $\R\times(\R/\Z)$, where $e^{2\pi i l x}$ encodes the hard momentum offset $m+l$. Define the imaginary dressing field and real relative crossing phase
\begin{equation}
\begin{aligned}
 \Theta_s(k,x)&=\sqrt b\sum_{d\ne0}\int\frac{U(p,k)}{2\pi d}\,e^{2\pi i d(a_p-x)}Z_d(dp),\\
 W_s(k,x)&=(\Theta_s(k,x)-\Theta_0(k,x))/i.
\end{aligned}
  \label{eq:Theta_W}
\end{equation}
Normal-ordering $e^{\Theta_s}$ yields precisely the vacuum factor $e^{-\Lambda_k/2}$ and vertex products $\prod_\alpha \sqrt{b}\,U(p_\alpha,k)/(2\pi d_\alpha)$ at offset $-\sum d_\alpha$. The variance of $W_s$ is the periodic bridge
\begin{align}
  V_b(k,s)
  &:= \E|W_s(k,x)|^2
   = \E|\Theta_s(k,x) - \Theta_0(k,x)|^2 \nonumber\\
  &= b\int U(p,k)^2\,\bfr(a_p)\,dF(p) \le |s|\gamma(k),
  \label{eq:Vb}
\end{align}
with $|V_b(k,s) - |s|\gamma(k)| \le s^2 J(k)/b$. In static space, $W_s(k,x)$ integrates the soft normal field along the oriented relative ballistic arc from $x - a_p$ to $x$ (with constant mode removed); cross-covariances between two clocks or rapidities equal signed arc intersections minus products of signed arc lengths, weighted by $b U U'\,dF$ (Sec.~P1 of~\cite{SM}).

In the grand-canonical Bose gas at fixed $b$, define also the independent real Gaussian zero-mode field $\xi(H_k)$ with covariance matching $\xi_L(H_k)$ (variance $J(k)$), and set
\begin{equation}
  W_s^{\mathrm{tot}}(k,x)
  = W_s(k,x) + \frac{s}{\sqrt{b}}\,\xi(H_k)
  \label{eq:Wtot}
\end{equation}
in the reference-velocity gauge, whereas $W_s^{\mathrm{tot}} = W_s$ in the sample-velocity gauge or in fixed-velocity-count hard rods.

\begin{theorem}[Zero-residual initial-field reconstruction]
\label{thm:recon}
In both the repulsive Lieb--Liniger gas ($0<c,\beta,z<\infty$) and classical equal-length hard rods ($\arod>0$, $r=1-\arod n>0$), at fixed $b\in(0,\infty)$ there is a family indexed by increasing approximation accuracy $\tau$ of initial observables $\widehat{X}_m^{(b,\tau)}(s)$---built solely from finite sums of offset initial hard waves, bounded exponentials of physical soft marked densities at wave numbers $2\pi d/L$, and (in the Bose reference-velocity gauge) initial conserved-charge zero modes---such that
\begin{equation}
  \lim_{\tau\to\infty}\limsup_{\substack{L\to\infty\\Lq^2\to b}}
    \big\|X_m(t) - \widehat{X}_m^{(b,\tau)}(s)\big\|_\sigma = 0,
  \label{eq:zero_resid}
\end{equation}
with the approximation chosen uniformly for $s$ in any compact interval $I\subset(0,\infty)$. In the Gaussian isometry representation, $\widehat{X}_m^{(b,\tau)}(s)$ approximates
\begin{equation}
  \int A(k)\,e^{isv_*(k)/q}\,e^{\Theta_0(k,x)}\,
       e^{i W_s^{\mathrm{tot}}(k,x)}\,H(dk,dx),
  \label{eq:formal_pred}
\end{equation}
where $v_*$ is the equilibrium recoil-midpoint velocity in the reference gauge, the sample velocity in the sample gauge, and the actual finite-count velocity for rods (with $\Theta_0$ retained to match the initial scattering dressing of $X_m(0)$, and the multiplier $e^{iW_s^{\mathrm{tot}}}$ shifting it to the evolved dressing).
\end{theorem}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{line.pdf}
  \caption{(a)~The periodic bridge $\bfr(a)$, the thermal variance integrand $\bfr(a)+a^2$, and the limiting $|a|$ versus relative flight $a=(v_p-v_k)s/b$. In the shaded interval $|a|\le1$, the thermal and linear curves coincide. Beyond it the thermal curve includes repeated windings.
  (b)~Hard rods of length one with $n_+=n_-=1/4$ and $w_\pm=\pm1$. The fixed shell $[5,6]$ in units of $1/q^2$ lies beyond the relative flight at $s=1$ but inside it at $s=2$. Equation~\eqref{eq:shell_exact} gives the two responses. Redrawing the displacement independently at $s=2$ removes the term linear in $\lambda$ in the exponent.}

  \label{fig:main}
\end{figure*}

\emph{Why zero residual holds and why finite Wick degrees fail.}---In the Bose gas (Secs.~L7, L8, and~P3 of~\cite{SM}), the weight of fixed-step densities at $2\pi d/L$ is exhausted by single moves (Proposition~\ref{prop:ff}) whose paired-graph correlations realize the circular noises $Z_d(dp)$ in the limit; products of offset hard waves and soft polynomials obey the same signed-move isometry, while subtracting $\Theta_0$ is indispensable because $X_m(0)$ is already dressed by $e^{\Theta_0}$. Because the omitted static mass vanishes by sum-rule exhaustion (Sec.~\ref{sec:exhaustion}) and each squared phase error is bounded by $\min\{4,|\Delta\phi|^2\}$ for phase difference $\Delta\phi$, the time-dependent error is controlled uniformly over $I$ without integrating a long-time remainder over $t$. The microscopic evolution enters solely to verify the comparison; the predictor uses initial observables alone. Any independent dynamical noise or orthogonal current contributing to the limiting line would necessarily produce a strictly positive squared residual in~\eqref{eq:zero_resid}.

Expanding the phase factor $e^{iW_s^{\mathrm{tot}}}$ in orthogonal Wick-ordered polynomials of all participating initial normal fields (nonzero harmonics $Z_d$ together with the zero mode $\xi(H_k)$ at fixed $b$ in the reference-velocity gauge) shows that the total real phase variance is
\begin{equation}
\begin{aligned}
 V_b^{\rm th}(k,s)&=V_b(k,s)+s^2J(k)/b\\
 &=b\int F(p)U(p,k)^2[\bfr(a_p)+a_p^2]dp
\end{aligned}
  \label{eq:Vtot}
\end{equation}
(or $V = V_b(k,s)$ when the zero mode is absent, with both tending to $V_\infty(k,s) = |s|\gamma(k)$ as $b\to\infty$). Because $\E|{:}(W_s^{\mathrm{tot}})^l{:}|^2 = l!\,V^l$, the orthogonal projection onto Wick polynomials of total degree at most $j$ captures only the fraction
\begin{equation}
  e^{-V}\sum_{l=0}^j \frac{V^l}{l!} < 1
  \qquad (V>0)
  \label{eq:wick_frac}
\end{equation}
of the squared norm at rapidity $k$. The deficit is positive at every finite degree for $V>0$. Its size follows from the initial covariance and the scattering vertex.

\subsection{Microscopic construction in classical hard rods}
\label{sec:rods}

To compare the quantum Bose gas directly with a classical interacting gas that also admits discrete velocity spectra, take $N$ equal hard rods of length $\arod>0$ on the ring of circumference $L$, $N/L\to n>0$, free-space fraction $r = 1 - \arod n > 0$, with fixed velocity counts: deterministic quantiles of a bounded piecewise-smooth compact velocity density for the continuous case, or finitely many speeds $w_1,\dots,w_{d_{\mathrm{sp}}}$ with positive fractions for the discrete case (Sec.~P2 of~\cite{SM}). In equilibrium, the free coordinates $y_1,\dots,y_N$ are independent uniform variables on $\R/\Z$. With $g(u) = \frac{1}{2}-\{u\}$ off $\Z$ and $g(0)=0$, the inverse gap map
\begin{align}
  x_i &= L y_i + \arod\sum_{j=1}^N g(y_i - y_j) \pmod{L}, \nonumber\\
  y_i(t) &= y_i + \frac{v_i t}{L},
  \qquad
  v_i = \frac{w_i - \arod L^{-1}\sum_{j=1}^N w_j}{r},
  \label{eq:rod_map}
\end{align}
gives the physical left endpoint of the rod carrying bare velocity $w_i$. Physical gaps equal $\arod$ plus $rL$ times the free gaps; between crossings $\dot{x}_i = w_i$, and at crossings the velocity swaps to the neighboring rod, proving measure invariance and fixing the Euler velocity $v_i$ deterministically with $dF = \lim L^{-1}\sum_i \delta_{w_i}$, $A=r$, and \emph{negative} displacement vertex $U = -\arod$.

The exact Fourier dressing of $X_m$, including its sign, follows from a periodic derivative identity without conditional cumulant truncation (Sec.~P2 of~\cite{SM}). Put $\kappa = q\arod$ and integrate $\partial_y \exp[2\pi i m y + i\kappa\sum_j g(y-y_j)]$ around the unit circle: between jumps the derivative multiplies by $iqrL$, while each jump at $y=y_i$ contributes $-2i\sin(\kappa/2)\,e^{iqx_i}$. Expanding $e^{i\kappa g(u)} = \sum_{d\in\Z} c_d e^{-2\pi i d u}$ with $c_d = \sin(\kappa/2)/(\kappa/2 - \pi d)$, the exact coefficient of $\prod_{i=1}^N e^{2\pi i d_i y_i}$ in $X_m$ is
\begin{equation}
  -\frac{qrL}{2\sqrt{L}\sin(\kappa/2)}\,
   \1_{\sum_i d_i = m}\prod_{i=1}^N c_{d_i}.
  \label{eq:rod_fourier}
\end{equation}
On the prescribed lists, $c_{m-O(1)}\sim -\arod/L$, $c_d\sim -q\arod/(2\pi d)$ for fixed $d\ne 0$, and $c_0^N \to e^{-bn\arod^2/24}$, matching Proposition~\ref{prop:ff} with $A=r$ and $U=-\arod$. To verify exhaustion, note that $f(u) = e^{-i\kappa u}[1 + u(e^{i\kappa}-1)]$ is the characteristic function of $c_d^2$ on $[0,1]$; integrating by parts twice in $\int_0^1 f(u)^N e^{2\pi i m u}\,du$ yields
\begin{equation}
\begin{aligned}
 \E|X_m|^2 &= \frac{q^2 r^2L}{4\sin^2(\kappa/2)}\,p_m\longrightarrow nr^2=\chi,\\
 (2\pi m)^2p_m&=4N\sin^2(\kappa/2)\\
 &\quad-\int_0^1(f^N)''(u)e^{2\pi i m u}\,du,
\end{aligned}
\label{eq:rod_exhaust}
\end{equation}

where $p_m$ is the Fourier coefficient of $f^N$. The integral vanishes because $f^N$ converges in $C^2[0,1]$ while $m\to\infty$. Under~\eqref{eq:rod_map}, the hard flight and side phases in~\eqref{eq:Theta_W} hold identically at finite $L$ with $b_L$ and the finite-sample speeds, and a paired-graph moment count verifies the isometry of Theorem~\ref{thm:recon}. For a bounded velocity mark $h(w)$, splitting into constant and empirically centered parts yields the dressed hard vertex $h(w) - \arod\int h\,dF$ (Sec.~P2 of~\cite{SM}).

Finally, to support the entropy-budget transfer in Sec.~\ref{sec:cost}, the unmarked wave $Y_s$ possesses uniformly bounded Laplace moments $\E e^{\lambda Y_s} \le C(\lambda,b)$ at every fixed $\lambda\in\R$ (Sec.~P2 of~\cite{SM}, avoiding bounded-difference bounds that grow like $Nq$): writing $N_y$ for the free-site counting process and $G(y)=e^{iqrLy+i\kappa N_y}$, the derivative identity bounds $\sqrt{L}|X_m| = |\int G_- dN_y|$ by $C|\int G_-(dN_y - N\,dy)|$, which splits at $y=1/2$ into a bounded-jump exponential martingale (with compensator $(N-N_{y-})\,dy/(1-y)$) plus the uniform empirical-process supremum $2\sup_y|N_y - Ny|$ (and its circle reversal on $[1/2,1]$). The same uniform exponential integrability holds in the Bose gas via the static renewal estimate (Sec.~S4 of~\cite{SM}).

\section{Initial Information Cost of a Density-Wave Movie}
\label{sec:cost}

\subsection{State classes, zero-record radii, and channel counting}
\label{sec:cost_setup}

Fix a compact clock interval $I = [s_-,s_+]\subset(0,\infty)$ of positive length $|I|>0$. An experimenter prepares an unknown initial state $\Gamma$ (density operator in the Bose gas, probability law on phase space in hard rods) within one of two global budgets around the equilibrium reference $\sigma$:
\begin{align}
  (1-a_0)\sigma &\le \Gamma \le (1+a_0)\sigma,
  \quad 0 < a_0 \le 1, \label{eq:band}\\
  D(\Gamma\|\sigma) &\le C_0,
  \quad 0 < C_0 < \infty, \label{eq:ent}
\end{align}
where $D(\Gamma\|\sigma) = \Tr[\Gamma(\log\Gamma - \log\sigma)]$ is the total relative entropy (Kullback--Leibler divergence classically). For rods the operator order is the corresponding likelihood band. Before knowing which clock $s\in I$ will be measured, the experimenter extracts $M$ \emph{single-copy scalar mean channels} $\mu_r(\Gamma) = \Tr(\Gamma O_r)$ ($r=1,\dots,M$), where each $O_r$ is an arbitrary preassigned real observable over the entire ring (including arbitrary nonlinear collective functions of initial fields or bin probabilities of collective POVMs), and then predicts $\Tr(\Gamma Y_s)$ for every $s\in I$ via an arbitrary (possibly nonlinear) decoder $\widehat{y}_s(\mu_1,\dots,\mu_M)$. Measurement bases/settings, separately calibrated hardware weights, reporting precision $\delta$, and scalar expectations $M$ are tracked separately: a multi-outcome basis can supply many scalar means from one setting, while each distinct real expectation counts as one channel.

Because $Y_s$ converges in distribution under $\sigma$ to a standard normal variable $G\sim\mathcal{N}(0,1)$ with uniform exponential tails (Secs.~S4, P2, and~P5 of~\cite{SM}), the sharp worst-case prediction error with \emph{zero} initial channels ($M=0$, predicting $0$) is
\begin{equation}
  R_*^{\mathrm{band}} = a_0\sqrt{\frac{2}{\pi}},
  \qquad
  R_*^{\mathrm{ent}} = \sqrt{2 C_0}.
  \label{eq:Rstar}
\end{equation}
Indeed, in the band class $|\Tr(\Gamma Y_s)| \le a_0\Tr(\sigma|Y_s|)\to a_0\E|G| = a_0\sqrt{2/\pi}$; in the entropy class, measurement of $Y_s$ and the scalar entropy inequality yield $|\Tr(\Gamma Y_s)| \le (C_0 + \log\Tr(\sigma e^{\pm t Y_s}))/t \to (C_0 + t^2/2)/t$, whose minimum over $t>0$ is $\sqrt{2C_0}$. If $\Gamma$ is known to be $\sigma$ or any translation-invariant state, $\Tr(\Gamma Y_s)=0$ identically (zero cost); above $R_*$, zero channels suffice in the limit.

\subsection{The sharp cost dichotomy}
\label{sec:cost_thm}

\begin{theorem}[Initial information cost of a density-wave movie]
\label{thm:cost}
Fix a compact clock interval $I = [s_-,s_+]\subset(0,\infty)$ with $|I|>0$, choose either the band~\eqref{eq:band} or entropy~\eqref{eq:ent} budget with zero-record radius $R_*$ in~\eqref{eq:Rstar}, and fix any tolerated error $0 < e < R_*$.
\begin{enumerate}
  \item \emph{Smooth velocities (lower bound, exact global means).} In both the repulsive Lieb--Liniger gas ($0<c,\beta,z<\infty$) and classical hard rods with a bounded piecewise-smooth compact velocity density, there exists $c_e>0$ such that for all sufficiently large $b$ and then all sufficiently large $L$ ($Lq^2\to b$), for any $M < c_e/q$ single-copy real observables $O_1,\dots,O_M$ (with expectations finite on the test class), there exist two valid states $\Gamma_+,\Gamma_-$ satisfying
  \begin{equation}
    \Tr(\Gamma_+ O_r) = \Tr(\Gamma_- O_r)
    \quad (1\le r\le M)
    \label{eq:exact_eq}
  \end{equation}
  and $\sup_{s\in I}|\Tr(\Gamma_+ Y_s) - \Tr(\Gamma_- Y_s)| > 2e$. In the Bose gas, $\Gamma_+$ and $\Gamma_-$ further agree inside every total-momentum sector, hence on the entire joint Bethe population law, energy, and particle-number distribution. Whenever $M = o(1/q)$ in the ordered limit, the minimax prediction error approaches $R_*$.
  \item \emph{Smooth velocities (upper bound, fixed error, $O(1)$ settings).} Under the same conditions, there exist $C_e,\delta_e>0$ and an integer $P$ independent of $q$ and $b$ such that a protocol using at most $P$ initial measurement settings ($P=1$ for rods) and at most $C_e/q$ predetermined scalar mean channels predicts $\Tr(\Gamma Y_s)$ uniformly over $s\in I$ to error $\le e$ even under arbitrary componentwise reporting noise $\le \delta_e$.
  \item \emph{Discrete-velocity exception.} In hard rods with $d_{\mathrm{sp}}$ distinct velocities, the required scalar channel count stays $O(1)$ independently of $q$: at most $2 d_{\mathrm{sp}} P$ raw means suffice in the band class, and at most $P\lceil 2\pi/\eta_3\rceil^{d_{\mathrm{sp}}}$ outer-clipped phase-grid means suffice in the entropy class (with $P$ and $\eta_3$ independent of $q$).
\end{enumerate}
\end{theorem}

Table~\ref{tab:regimes} summarizes how the channel count, measurement settings, and physical mechanisms vary across preparations and models. The theorem explains why a single interacting gas (hard rods) exhibits both $\Theta(1/q)$ and $O(1)$ scaling: the $1/q$ factor comes from ballistic carrier dispersion across a continuous band of speeds over duration $|I|/q^2$, not from the soft diffusive dressing, which can be frozen across packets of scaled width $w = O(1)$.

\begin{table*}[t]
  \caption{Initial information cost over a fixed positive interval of diffusive times, for the operator or entropy constraint. Each scalar channel is a single-copy mean. Here $0<e<R_*$, and $P$ is the number of clock packets at the chosen accuracy.}
  \label{tab:regimes}
  \begin{ruledtabular}
  \begin{tabular}{@{}p{.27\textwidth}@{\hspace{7pt}}p{.30\textwidth}@{\hspace{7pt}}p{.15\textwidth}@{\hspace{7pt}}p{.22\textwidth}@{}}
    System & Initial readout & Means & Measurement settings \\\hline
    Translation-invariant state & None; the mean is zero & 0 & None \\[2pt]
    Repulsive Bose gas & Chirped array interferometer & $\Theta(1/q)$ & $P$ nonlocal bases \\[2pt]
    Rods, smooth velocities & Inverse gap map and soft phase & $\Theta(1/q)$ & One phase-space basis \\[2pt]
    Rods, finitely many speeds & Packet quadratures or clipped phase grid & $O(1)$ & One phase-space basis \\

  \end{tabular}
  \end{ruledtabular}
\end{table*}

\subsection{Upper protocol: packet interferometer and entropy transfer}
\label{sec:upper}

To prove the upper bounds of Theorem~\ref{thm:cost} (Secs.~P4 and~P5 of~\cite{SM}), partition $I$ into $P \le 1 + |I|/w$ packets $[s_0,s_0+w]$ of scaled width $w>0$, restrict the hard rapidities to a compact union $K$ of regular velocity branches losing normalized rms $\eta_1$, and within each packet freeze the soft crossing phase $W_s$ at $s_0$ while retaining the full residual carrier rotation $e^{i(s-s_0)v/q}$. By~\eqref{eq:Vb}, freezing $W_s$ across $[s_0,s_0+w]$ incurs normalized rms error at most $\sqrt{w\bar{\gamma}}$, where $\bar{\gamma} = \chi^{-1}\int\gamma\,d\chi$, independently of $q$ and $b$.

\emph{Chirped two-cyclic-translation readout (Bose gas).}---Choose an even integer height $H\ge 4$ and integer width $h > 2D$ (where $D$ is the soft-harmonic cutoff). Tile each retained hard and soft integer-coordinate band by rectangular arrays
\begin{equation}
  i = i_B + \ell m + u,
  \qquad 0\le \ell < H,\quad 0\le u < h,
  \label{eq:tiling}
\end{equation}
consisting of $H$ successive periods of $m$ split into $h$-wide aligned columns (with identical conventions on both parity lattices). Apply a diagonal gauge $\varphi_i$ (zero on $\ell=0$) satisfying $\varphi_{i+m} - \varphi_i = s_0 v(Y^{-1}(y_i+q/2))/q$ inside each array, where $Y(k) = k + \int\phi(k-p)r(p)\,dp$ is the equilibrium counting function, and pass to the two-dimensional cyclic Fourier basis of $E_{ji} = e^{i(\varphi_j-\varphi_i)}c_j^\dagger c_i$ with commuting occupations $n'_{B\alpha j}$ (where cyclic shift $(r,d)$ has eigenvalue $e^{2\pi i(r\alpha/H + dj/h)}$). Because within-layer gauge differences are $O(H|d|/(Lq))$, soft shifts $(0,d)$ are unrotated to leading order and define an imaginary soft phase $\Theta_{s_0}^c(k_{\mathrm{cell}},x_j)$ ($x_j = j/h$) evaluated at a common cell rapidity on each regular velocity cell of width $\le q$ (via a finite smooth tensor approximation for $U$ and soft phases). With $v_B$ the midpoint velocity of the first-layer start of array $B$, the simultaneous packet observables are
\begin{equation}
\begin{aligned}
  D_s &= L^{-1/2}\sum_{B\subset K} A_B e^{i(s-s_0)v_B/q}\\
      &\quad\times\sum_{\alpha,j} e^{2\pi i\alpha/H+\Theta_{s_0}^c(k_{\rm cell},x_j)} n'_{B\alpha j},\\
  d_s &=\sqrt{2/\chi}\operatorname{Re}D_s.
\end{aligned}
  \label{eq:Ds_bose}
\end{equation}
All $d_s$ within a packet commute with one another even though the original carrier and bath fields do not commute at finite $L$.

Crucially, the soft phase is exponentiated \emph{before} discarding the wrap boundary at $\ell = H-1$: in the paired-graph comparison (Sec.~P4 of~\cite{SM}), the lost last-layer ordinary hard mass and the added cyclic wrap mass each equal $1/H$ of the retained mass because $|e^{\Theta_{s_0}^c}|^2 = 1$ pointwise in $x_j$ (no factor growing with $e^{\Lambda_k}$ appears). Combining the hard-tail error $\eta_1$, the reference-to-sample velocity error $C_K s_+/\sqrt{b}$, the frozen-soft error $\sqrt{w\bar{\gamma}}$, the layer-drift phase error $C_v H w$ (where $C_v$ bounds $|(v\circ Y^{-1})'|$ on $K$), the boundary error $2/\sqrt{H}$, and soft/seam truncation error $\eta_2$ gives
\begin{align}
  \limsup_{\substack{L\to\infty\\Lq^2\to b}}
  \sup_{s\in[s_0,s_0+w]} \|Y_s - d_s\|_\sigma
  &\le \eta_1 + \frac{C_K s_+}{\sqrt{b}}
     + \sqrt{w\bar{\gamma}} \nonumber\\
  &\quad + C_v H w + \frac{2}{\sqrt{H}} + \eta_2.
  \label{eq:rms_budget}
\end{align}
The order of selection is decisive: choose $H$ first, then $w$ (fixing $P\le 1+|I|/w$ independently of $q$ and $b$), then $b$ sufficiently large, and finally at each $b$ refine the soft cutoff $D$ (whose harmonic tail variance is at most $b\sup_K\int U^2 dF/(2\pi^2 D)$), soft band tail ($\le b\sup_K\int_{\mathrm{tail}}U^2 dF/12$), and array width $h$ so that $\eta_2$ fits the budget.

\emph{Rod readout and discrete-speed exception.}---In hard rods, invert the initial gap map~\eqref{eq:rod_map}, set $j_i = \lfloor m y_i\rfloor$, $z_i = (j_i + 1/2)/m$, and $u_i = e^{2\pi i m y_i}$, and form
\begin{equation}
  D_s = \frac{r}{\sqrt{L}}\sum_{i=1}^N
        u_i\,e^{is v_i/q}\,e^{\Theta_{s_0}^c(w_i,z_i)},
  \label{eq:Ds_rod}
\end{equation}
using the cell centers $z_i$ only in the soft sums and offset arguments (incurring rms error $O(|d|/m)$ per soft harmonic). Equation~\eqref{eq:rms_budget} then holds without the velocity-fluctuation, $H$, or $C_v Hw$ terms, and all packets share a single initial coordinate-velocity measurement.

\emph{Clock grid, outer clipping, and resource budgets.}---On the retained speed band $|v|\le V$, shifting $s$ to $s'$ inside a packet changes $d_s$ by at most $V|s-s'|/q$ in limiting normalized rms. Evaluating $d_s$ on a mesh of spacing $q\eta_3/(1+V)$ therefore requires at most $2P + |I|(1+V)/(q\eta_3) = O(1/q)$ real scalar outputs (doubled for both quadratures), with velocity accuracy $O(q\eta/s_+)$ and frequency accuracy $O(q^2\eta/s_+)$. In the band class~\eqref{eq:band}, because $\E_\sigma d_s = 0$ by sign symmetry, an rms error $\eta$ transfers directly to mean error $\le a_0\eta$. In the entropy class~\eqref{eq:ent}, rare coherent events require an \emph{outer clip} $c_T(x) = \max(-T,\min(T,x))$ applied to $d_s$ before taking expectations (Sec.~P5 of~\cite{SM}): the discarded tail of the true wave $Y_s$ is bounded for any $t'>0$ by
\begin{equation}
  \frac{C_0 + \log\!\big[1 + e^{-t' T}\Tr(\sigma e^{2t'|Y_s|})\big]}{t'},
  \label{eq:outer_clip}
\end{equation}
which vanishes by taking $t'$ large and then $T$ large (via the uniform Laplace bounds of Secs.~S4 and~P2), while the difference $\Delta = c_T(Y_s) - c_T(d_s)$ (whose rms is $\le \eta + o(1)$) transfers to mean error at most
\begin{equation}
  u + 2T\min\!\left\{1,\frac{C_0 + \log 2}{\log(1/p)}\right\},
  \quad
  p = \min\!\left(1,\frac{(\eta+o(1))^2}{u^2}\right),
  \label{eq:ent_transfer}
\end{equation}
for any $u>0$, via the binary relative-entropy bound on $\{|\Delta|>u\}$. For $d_{\mathrm{sp}}$ discrete rod speeds, one retains the two scalar quadratures per speed in each packet ($2 d_{\mathrm{sp}} P$ channels in the band class) and rotates the carrier analytically in the decoder; under the entropy constraint, since clipping a sum is not a function of separate means, one instead grids the $d_{\mathrm{sp}}$-dimensional phase torus at angular mesh $\eta_3$ and measures the clipped score at all $P\lceil 2\pi/\eta_3\rceil^{d_{\mathrm{sp}}}$ grid points. For any protocol reporting $M$ bounded scores in $[-T,T]$ to accuracy $\delta$, nearest-grid decoding has Lipschitz constant $1$, requiring $\lceil\log_2(1+4T/\delta)\rceil$ bits per score and $\lceil 8T^2\delta^{-2}\log(2M/\alpha_{\mathrm{fail}})\rceil$ independent copies per setting for overall failure probability $\alpha_{\mathrm{fail}}$.

\subsection{Lower bound: sign flips, hyperplane subdivision, and exact-equality witnesses}
\label{sec:lower}

Proving the $\Theta(1/q)$ lower bound requires a genuinely stronger mechanism than $L^2$ orthogonality: as shown by Malykhin~\cite{Malykhin2022} (Thms.~A, 1.1--1.2, and~B), orthogonal vectors supported on rare events can all be negligible under $L^1$ (absolute) loss. Our proof (Secs.~P4 and~P5 of~\cite{SM}) proceeds in three steps.

\emph{Step 1: Independent sign reversals and uniform conditional norm.}---In the Bose readout~\eqref{eq:Ds_bose}, shifting $\alpha \mapsto \alpha + H/2$ inside any chosen array $B$ corresponds in the original integer basis to multiplying layer $\ell$ by $(-1)^\ell$, which preserves every diagonal Gibbs weight and leaves all soft outcomes invariant while negating the hard amplitude of array $B$. In rods~\eqref{eq:Ds_rod}, negating $u_i \mapsto -u_i$ conditional on cell centers $z_i$ does the same. On the clock grid $s_j = s_0 + j q$ ($1\le j\le J := \lfloor w/q\rfloor$), conditional on an orbit $\mathcal{O}$ under all array (or particle) flips, the reading vector has the exact form $d = A_{\mathcal{O}}\varepsilon$, where $\varepsilon$ is a vector of independent fair $\pm 1$ signs.

We establish a constant $C$ \emph{independent of $b$ and the array width $h$} such that, with probability tending to one at each fixed $b$,
\begin{equation}
  \|A_{\mathcal{O}}\|_{\ell^2\to\ell^2} \le C.
  \label{eq:A_opnorm}
\end{equation}
Partition each regular velocity branch into cells of width $\in[q/2,q]$. In rods, the quantile bound immediately caps the squared amplitude per cell at $O(q)$. In the Bose gas, write $z_{Bj} = \sum_\alpha e^{2\pi i\alpha/H} n'_{B\alpha j}$. Conditional on any original occupation ket, distinct arrays have independent outcomes (unitaries preserve array particle numbers and exterior ordering signs cancel in probabilities); for any $f\in\C^h$, the one-particle matrix of $\sum_j f_j z_{Bj}$ has zero diagonal and squared Hilbert--Schmidt norm $H\sum_j |f_j|^2$, forcing $\E z_B z_B^* \le H\mathbf{1}$. Each cell contains at most $C_K qL/(Hh)$ arrays. Because $qL\to\infty$ while $h,H$ are fixed, scalar bounded-difference concentration on a finite sphere net in $\C^h$ and a union bound over $O(1/q)$ cells yield $\|\sum_{B\in\mathrm{cell}} z_B z_B^*\| \le C_{K,H} qL/h$ with failure probability $O_{b,h,H}(q^{-1}e^{-c_{b,h,H}qL})$. Since the soft phase vector on a cell is \emph{common} to all arrays in that cell and has squared norm $h$, masking leaves a cell amplitude squared of $O_{K,H}(q)$ regardless of soft correlations. For any $t\in\R^J$ and trigonometric polynomial $P(v) = \sum_{j=1}^J t_j e^{ijv}$, the interval Sobolev inequality and periodic Parseval give
\begin{align}
  \sum_{\mathrm{cells}} q\sup_{\mathrm{cell}} |P|^2
  &\le C_K \int_{\text{band}} \big(|P|^2 + q^2|P'|^2\big)\,dv \nonumber\\
  &\le C'_K(1 + w^2)\sum_{j=1}^J |t_j|^2,
  \label{eq:sobolev}
\end{align}
proving~\eqref{eq:A_opnorm} (Sec.~P4 of~\cite{SM}).

\emph{Step 2: Weighted-$L^1$ separation via hyperplane subdivision.}---Let $\mathcal{M}$ be any $m$-dimensional real space of score functions on the static outcomes ($m < J$), and let $\psi:\R\to\R$ be smooth, odd, bounded, nonnegative on $[0,\infty)$, with bounded first two derivatives and $w(x) := |\psi(x)|$. Then for every $T>0$ (Sec.~P5 of~\cite{SM}),
\begin{equation}
\begin{aligned}
 &\frac1J\sum_{j=1}^J\inf_{p_j\in\mathcal M}\E\,[w(d_j)|d_j-p_j|]\\
 &\quad\ge \frac1J\sum_{j=1}^J\E[\psi(d_j)d_j]-\frac{\|\psi\|_\infty}{T}\max_j\E d_j^2\\
 &\qquad-C_{K,H,\psi}T\sqrt{\frac{m}{J}\log\!\left(\frac{2\enat J}{m}\right)}-o(1).
\end{aligned}
  \label{eq:L1_lower}
\end{equation}
At each outcome, the vector $(p_1,\dots,p_J)$ lies in a fixed subspace $E\subset\R^J$ of dimension $\le m$. Clipping to $[-T,T]$ loses at most $(|d_j|-T)_+$, and writing $c_T(z_j) = \frac{1}{2}\int_{-T}^T \sgn(z_j-u)\,du$ reduces $\sup_{z\in E}\sum_j \psi(d_j)c_T(z_j)$ to $T$ times the maximum against sign vectors $\sgn(z_j-u)$, which number at most $\sum_{i=0}^{m+1}\binom{J}{i}$ by hyperplane subdivision in $m+1$ variables. For each fixed sign vector $h\in\{\pm 1\}^J$, $F(\varepsilon) = \sum_j h_j \psi((A_{\mathcal{O}}\varepsilon)_j)$ has conditional mean zero; on the good event~\eqref{eq:A_opnorm}, Taylor expansion bounds the summed squared flip increments by $8J(C^2\|\psi'\|_\infty^2 + C^4\|\psi''\|_\infty^2)$, so entropy tensorization over independent coins gives a conditional sub-Gaussian parameter $C_{K,H,\psi}\sqrt{J}$. Taking a union bound over all sign patterns yields~\eqref{eq:L1_lower} without assuming either a high-dimensional central limit theorem or mutual commutativity of the input observables.

\emph{Step 3: Positive quantum preparation lift and exact-equality twins.}---Let $\mathcal{A}(f) := \sqrt{\sigma}\,f(\text{array outcomes})\,\sqrt{\sigma}$ denote the positive trace-preserving preparation map from classical densities on the array PVM outcomes to quantum states (for rods, multiplication by $f$). By the classical-to-quantum mixing inequality, $D(\mathcal{A}(f)\|\sigma) \le \E(f\log f)$, and bounded densities inherit the operator band~\eqref{eq:band}. Let $\mathcal{P}$ translate a state by half a wavelength ($\pi/q$), so that $\mathcal{P}^* Y_j = -Y_j$. Pull back the $M$ requested real observables $O_r$ via $(1-\mathcal{P})\mathcal{A}$ and take their odd parts under simultaneous sign reversal $\varepsilon\mapsto -\varepsilon$; these span an $m\le M$-dimensional space $\mathcal{M}$.

Choosing an index $j$ attaining at least the average in~\eqref{eq:L1_lower}, weighted-$L^1$ duality supplies an odd bounded witness $u$ with $|u|\le w(d_j)$, $\E(up)=0$ for all $p\in\mathcal{M}$, and $\E(u d_j)$ arbitrarily close to the right-hand side of~\eqref{eq:L1_lower}. Given an even density $f$ such that $f\pm u$ satisfies the chosen budget, define the twin states
\begin{equation}
  \Gamma_\pm = \frac{1}{2}\big[\mathcal{A}(f\pm u) + \mathcal{P}\mathcal{A}(f\mp u)\big].
  \label{eq:twins}
\end{equation}
The two states have exactly equal means for all $M$ records, provided the scores are integrable in the reference state. In the Bose gas $\Gamma_+-\Gamma_-=(1-\mathcal P)\mathcal A(u)$ has zero restriction to every total-momentum block: translation acts there by a scalar phase. Thus even the full diagonal in the Bethe basis agrees. The two bare density means are opposite, with $\Tr(\Gamma_+Y_j)=\Tr(\mathcal A(u)Y_j)$ differing from $\E(u d_j)$ by at most
\begin{equation}
  \|u\|_\infty\big(\|Y_j - d_j\|_\sigma + \|[Y_j,\sqrt{\sigma}]\|_{\HS}\big),
  \label{eq:witness_transfer}
\end{equation}
requiring only a single commutator of $Y_j$ with $\sqrt{\sigma}$ and no commutator bound on $u$. Taking $f=1$, $\psi(x) = a_0\tanh(Rx)$ in the band class yields $\E[\psi(d_j)d_j] \to a_0\E|G| = R_*^{\mathrm{band}}$ as $R\to\infty$; taking $t<\sqrt{2C_0}$, a smooth bounded odd saturation $l(x)$ ($|l(x)|\le |x|$), $\psi(x) = \sinh(t\,l(x))$, $Z_j = \E\cosh(t\,l(d_j))$, and $f = \cosh(t\,l(d_j))/Z_j$ in the entropy class and dividing the separating witness by $Z_j$ gives relative entropy at most the tilt entropy $\to t^2/2 < C_0$ and normalized separation $\E[d_j\sinh(t\,l(d_j))]/Z_j \to t$, which approaches $R_*^{\mathrm{ent}} = \sqrt{2C_0}$. Choosing $R$ (or $t$ and $l$) first for a strict margin above $e$, then $T$, $\eta$, $H$, $w$, $b$, and finally $m/J$ small enough completes the proof of Theorem~\ref{thm:cost}.

\section{Testing the Sign of Scattering Displacement and Shell Arrival}
\label{sec:masks}

\subsection{One-sided particle-count masks}
\label{sec:lr_mask}

The diffusive line width $\gamma(k) = \int F(p)U(p,k)^2|v(p)-v(k)|\,dp$ depends only on $U^2$; it erases the \emph{sign} of the scattering displacement $U(p,k)$ and cannot distinguish deterministic crossings along relative ballistic paths from an independent Gaussian phase shift of identical variance. Both features become directly measurable by masking the initial calibrated hard wave with the unmarked particle count on one side of its starting position (Sec.~P6 of~\cite{SM}).

Fix a center clock $s_*>0$, a mask length parameter $R\in(0,b)$, and a smooth compact nonnegative nonzero rapidity weight $h$. For a fractional ring coordinate $x\in[0,1)$, define the centered unmarked left and right particle counts over physical length $R/q^2$,
\begin{align}
  Z_L^{\leftarrow}(x) &= q\big\{N([Lx - R/q^2, Lx]) - N R/b_L\big\}, \nonumber\\
  Z_L^{\rightarrow}(x) &= q\big\{N([Lx, Lx + R/q^2]) - N R/b_L\big\}.
  \label{eq:Z_LR}
\end{align}
At finite harmonic truncation, $Z_L^{\delta}(x)$ ($\delta\in\{\leftarrow,\rightarrow\}$) is a linear combination of commuting unmarked initial density harmonics converging to the Gaussian soft field
\begin{equation}
  Z^{\leftarrow}(x)
  = \sqrt{b}\sum_{d\ne 0} e^{-2\pi i d x}
    \frac{e^{2\pi i d R/b}-1}{2\pi i d}\int A(p)\,Z_d(dp),
  \label{eq:Z_lim}
\end{equation}
and symmetrically $(1 - e^{-2\pi i d R/b})/(2\pi i d)$ for $Z^{\rightarrow}(x)$. The sharp indicator count has the same limit (Secs.~P6, S1, S3, and~S4 of~\cite{SM}): in the Bose gas, harmonics $d$ not divisible by the renewal-grid count $M_{\mathrm{grid}} = \lfloor L\rfloor$ have uniformly bounded structure factors by the renewal-error generating-function estimate, whereas resonant harmonics $d = k M_{\mathrm{grid}}$ ($k\ne 0$) contribute at most $C b_L L\sum_{k\ne 0}(k M_{\mathrm{grid}})^{-2} = O(b_L/L)$ in variance using $\E N^2/L = O(L)$ and continuous translation invariance. In hard rods, inverting~\eqref{eq:rod_map} directly gives the centered physical count as $r$ times the centered free count up to $o_{L^2}(\sqrt{L})$.

To assemble the masked initial challenge $M_\delta$ at total momentum $q$, expand $e^{i\lambda Z_L^\delta(x)}$ in offset harmonics $e^{2\pi i l x}$ (via a finite Fej\'{e}r sum refined after $L\to\infty$) and place each harmonic coefficient on the \emph{left} of the offset-calibrated hard wave $B_l(h;s_*)$ representing $A h e^{is_* v_*/q} e^{2\pi i l x + \Theta_0}$ against $H$. In rods, $B_l(h;s_*)$ uses the inverted velocity mark $f + (\arod/r)\int f\,dF_L$ with $f = r h e^{is_* v/q}$; in the Bose gas, $B_l(h;s_*)$ uses the charge filter~\eqref{eq:charge_filter} at momentum $q_l = q + 2\pi l/L$ with offset-corrected recoil denominator $\sinc(s_* q_l v'(k)/(2r_0 q A(k)))$ and argument $\Delta Q_{g_L}/q_l$, keeping the carrier modulation $s_*/q$ identical across offsets. Note that the soft leg uses only plain unmarked particle counting (allowed rms count error $O(\eta/(|\lambda|q))$), whereas the hard leg retains velocity resolution (charge-increment precision $O(q\eta)$). Real and imaginary parts of $\Tr(\sigma M_\delta^\dagger X_m(t))$ are read on separate copies as weak Hermitian quadrature sources (never by destructive sequential measurements), with ordered and symmetrized expectations agreeing in the limit via the vanishing hard-soft commutator (Secs.~P3 and~P6 of~\cite{SM}).

\begin{theorem}[Signed-mask detuning contrast]
\label{thm:mask}
For $s = s_* + q u$ (physical time $t = s_*/q^2 + u/q$) for bounded detuning $u$ and fixed $\lambda\in\R$, in the ordered limit~\eqref{eq:limits},
\begin{align}
  \mathcal{C}_\delta(\lambda, u)
  &:= \lim_{b\to\infty}\lim_{\substack{L\to\infty\\Lq^2\to b}}
      \Tr\!\big(\sigma M_\delta^\dagger X_m(t)\big) \nonumber\\
  &= \int \overline{h(k)}\,e^{i u v(k)}\nonumber\\
  &\quad \times\exp\!\left[
       -\frac{s_*\gamma(k) + \lambda^2 R\chi - 2\lambda G_\delta(k)}{2}
     \right] d\chi(k),
  \label{eq:Cdelta}
\end{align}
where $v_p=v(p)$, $v_k=v(k)$ and the signed arc-overlap kernels are
\begin{equation}
\begin{aligned}
 G_\leftarrow(k)&=\int U(p,k)A(p)\min\{R,s_*(v_p-v_k)_+\}\,dF(p),\\
 G_\rightarrow(k)&=-\int U(p,k)A(p)\min\{R,s_*(v_k-v_p)_+\}\,dF(p).
\end{aligned}
  \label{eq:Gdelta}
\end{equation}
In particular, at center ($u=0$), the left-minus-right slope at $\lambda=0$ is
\begin{equation}
\begin{aligned}
 &\left.\partial_\lambda(\mathcal C_\leftarrow-\mathcal C_\rightarrow)\right|_{\lambda=0,u=0}\\
 &=\int h(k)e^{-s_*\gamma(k)/2}\left[G_\leftarrow(k)-G_\rightarrow(k)\right]d\chi(k).
\end{aligned}
  \label{eq:lr_slope}
\end{equation}
\end{theorem}

Equation~\eqref{eq:Cdelta} follows immediately from Theorem~\ref{thm:recon}: the two initial dressings $\Theta_0$ cancel between $M_\delta^\dagger$ and $X_m(t)$, leaving the Gaussian characteristic function of $W_s - \lambda Z^\delta$ (Sec.~P6 of~\cite{SM}). A detuning $qu$ perturbs $W_s$ in rms by at most $\sqrt{q|u|\gamma}$, so one common hard calibration covers the entire detuning window $t = s_*/q^2 + u/q$ (whereas two predeclared centers require two tags; for a smooth velocity distribution an untuned challenge gives zero limiting contrast by Fourier decay of $e^{isv/q}$).

The sign of the centered contrast distinguishes three cases:
\begin{enumerate}
  \item For the repulsive Lieb--Liniger gas ($0<c,\beta,z<\infty$), $U(p,k)>0$, so both the slope~\eqref{eq:lr_slope} and the finite difference $\mathcal{C}_\leftarrow(\lambda,0) - \mathcal{C}_\rightarrow(\lambda,0)$ are strictly \emph{positive} for all $\lambda>0$.
  \item For equal-length hard rods ($\arod>0$) with velocity spread on the sampled support, $U = -\arod < 0$, so both the slope~\eqref{eq:lr_slope} and $\mathcal{C}_\leftarrow(\lambda,0) - \mathcal{C}_\rightarrow(\lambda,0)$ are strictly \emph{negative} for all $\lambda>0$.
  \item For an independent Gaussian phase shift of identical variance $s_*\gamma(k)$, the left and right responses coincide at the baseline $e^{-\lambda^2 R\chi/2}\int \bar{h} e^{iuv - s_*\gamma/2}\,d\chi$, which is nonzero at $u=0$.
\end{enumerate}
At a narrow selected rapidity $k$, optimizing $\lambda = G_\delta/(R\chi)$ leaves residual phase variance $s_*\gamma - G_\delta^2/(R\chi) \ge0$ (strict by Cauchy--Schwarz in a smooth gas because a single unmarked count cannot match velocity-dependent arcs on both sides), quantifying the exact price of omitting velocity marks in the soft leg.

\subsection{Ballistic arrival of a distant scattering shell}
\label{sec:shell}

To isolate the \emph{ballistic propagation} of the crossing memory from any fitted clock kernel, consider two-species hard rods of length $\arod$, species densities $n_\pm$, bare velocities $w_- < w_+$, and relative effective speed $v_d = v_+ - v_- = (w_+ - w_-)/r > 0$ (Sec.~P6 of~\cite{SM}). Prepare the slow-isolating initial mark $h = \1_- + \arod n_-/r$ (whose dressed vertex is $\1_-$), observe the physical slow density (whose dressed vertex is $\1_- - \arod n_-$) after removing its known scalar carrier phase $e^{isv_-/q}$, and mask the initial slow wave by the unmarked left count over a \emph{distant shell} $[R_1/q^2, R_2/q^2]$ ($0 < R_1 < R_2 < b$).

Evaluating the arc intersection in~\eqref{eq:Cdelta} replaces $d\chi$ by $n_-(1-\arod n_-)$, $R\chi$ by $(R_2-R_1)\chi$, $s\gamma$ by $s\arod^2 n_+ v_d$, and $G_\leftarrow$ by
\begin{equation}
 G_{\rm shell}=-\arod r n_+\,[\min(R_2,sv_d)-R_1]_+.
 \label{eq:shell_overlap}
\end{equation}
Our initial prediction was a zero slope at the first clock for $R_1<s_1v_d<R_2<s_2v_d$. Equation~\eqref{eq:shell_overlap} gives a negative first slope in that geometry: the flight already overlaps the shell. A zero first slope requires $s_1v_d\le R_1$. For example, setting $\arod=1$, $n_+=n_-=1/4$, $w_\pm=\pm1$ gives $v_d=4$. A fixed shell with $(R_1,R_2)=(5,6)$ now gives
\begin{equation}
 \mathcal C_{\rm shell}(\lambda;s)=\frac{3}{16}e^{-\lambda^2/16}
 \begin{cases}
 e^{-1/2}, &s=1,\\ e^{-1-\lambda/8},&s=2 .
 \end{cases}
 \label{eq:shell_exact}
\end{equation}
The slopes are $0$ and $-3/(128\mathrm e)$, respectively. An independent shift of equal variance reproduces both unmasked amplitudes but misses the second slope [Fig.~\ref{fig:main}(b)].

\section{Discussion}
The width involves the square of a displacement. A count on just one side of the initial wave retains its sign. The thermal norm comparison tests the displacement on the same sample, accounting for the full density mode in the stated order of limits. The ballistic frequency spread then sets the cost of tracking its uncalibrated mean.

The resource matters. Even supplying the joint marginals of every fixed number of intervals of lengths $o(L)$ at fixed positive trace-norm precision leaves the no-record radius unchanged in the smooth gases when there are $o(1/q)$ exact global means~\cite{SM} (P9, S5). If one instead pools copies before reporting a bounded score at fixed precision, the optimal number of reported scores is $\Theta(\log(1/q))$ at sufficiently small fixed error~\cite{SM} (P8). The protocol computes maxima over overlapping subsets of a grid that still resolves $O(1/q)$ frequencies.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820259/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820259}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}


\begin{thebibliography}{99}
\bibitem{DeNardis2018PRL} J. De Nardis, D. Bernard, and B. Doyon, \href{https://arxiv.org/abs/1807.02414v2}{arXiv:1807.02414v2}, Eqs.~(5), (9)--(10), and (13).

\bibitem{DeNardis2019GHD} J. De Nardis, D. Bernard, and B. Doyon, \href{https://arxiv.org/abs/1812.00767v4}{arXiv:1812.00767v4}, Secs.~2.4, 3.3, 4.1--4.3 and 5.

\bibitem{Gopalakrishnan2018} S. Gopalakrishnan, D. A. Huse, V. Khemani, and R. Vasseur, \href{https://arxiv.org/abs/1809.02126v3}{arXiv:1809.02126v3}, Eqs.~(12)--(19).

\bibitem{FerrariOlla2024} P. A. Ferrari and S. Olla, \href{https://arxiv.org/abs/2305.13037v5}{arXiv:2305.13037v5}, Eqs.~(2.11)--(2.15), Theorem~3.2 and Eq.~(3.8).

\bibitem{Huebner2025LR} F. H\"ubner, L. Biagetti, J. De Nardis, and B. Doyon, \href{https://arxiv.org/abs/2408.04502v3}{arXiv:2408.04502v3}, Eqs.~(4), (6)--(10), and (S39)--(S45).

\bibitem{Huebner2026Rods} F. H\"ubner, L. Biagetti, J. De Nardis, and B. Doyon, \href{https://arxiv.org/abs/2503.07794v2}{arXiv:2503.07794v2}, Eqs.~(18)--(20), (23)--(31), and Apps.~B and D.

\bibitem{SM} See Supplemental Material for the Bose line and coherent trials (L), ring measurements and information costs (P), static estimates (S), thermal insertions (E) and susceptibilities (V).

\bibitem{Dorlas1993}
T. C. Dorlas,
Commun. Math. Phys. \textbf{154}, 347 (1993),
\href{https://doi.org/10.1007/BF02097001}{doi:10.1007/BF02097001},
Secs.~2--5, Theorems~3.1 and~5.1.

\bibitem{Emsiz2010} E. Emsiz, \href{https://arxiv.org/abs/1009.4487v1}{arXiv:1009.4487v1}, Theorem~1 and the discussion after Eq.~(11).

\bibitem{WenScalar2026}
J. Wen,
\emph{Euler Limit of the Repulsive Lieb--Liniger Gas after Release from a Local Potential},
Zenodo v1.1.0 (2026),
\href{https://doi.org/10.5281/zenodo.25726433}{doi:10.5281/zenodo.25726433},
Theorem~1 and Supplement Secs.~2--8, Eqs.~(2.1)--(2.4), (6.1), (6.4).

\bibitem{WenCurrents2026}
J. Wen,
\emph{Which Initial Data Determine Euler-Scale Currents in the Repulsive Lieb--Liniger Gas?},
Zenodo v1.0.0 (2026),
\href{https://doi.org/10.5281/zenodo.25706250}{doi:10.5281/zenodo.25706250},
Theorems~1--4 and Supplement Parts~T1--T8, I1--I7, F1--F7, L1--L10, and~N.

\bibitem{Granet2021} E. Granet, \href{https://arxiv.org/abs/2010.11184v2}{arXiv:2010.11184v2}, Eqs.~(15)--(21) and (100)--(103).

\bibitem{DeNardisPanfil2015} J. De Nardis and M. Panfil, \href{https://arxiv.org/abs/1411.4537v4}{arXiv:1411.4537v4}, Sec.~2.2, Eqs.~(2.8), (2.12)--(2.14).

\bibitem{DeNardisPanfil2018} J. De Nardis and M. Panfil, \href{https://arxiv.org/abs/1712.06581v5}{arXiv:1712.06581v5}, Apps.~B.3--B.4, Eqs.~(199)--(209).

\bibitem{Cataldini2022} F. Cataldini \emph{et al.}, \href{https://arxiv.org/abs/2111.13647v3}{arXiv:2111.13647v3}, Fig.~4 and Eqs.~(3)--(4).

\bibitem{Malykhin2022} Y. Malykhin, \href{https://arxiv.org/abs/2205.03453v3}{arXiv:2205.03453v3}, Theorems~A, B, 1.1, and 1.2.

\bibitem{TorchbearerWen2026}
J. Wen, M. Liu, and C.-K. Duan,
\emph{Autonomous theoretical research with persistent memory and blinded verification},
Zenodo v1.1.0 (2026),
\href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333}.

\end{thebibliography}
\end{document}